\documentclass[11pt,reqno]{amsart}

\usepackage[left=0.88in,right=0.88in,top=0.82in,bottom=0.82in,footskip=22pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\AtBeginEnvironment{thebibliography}{\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Sharp bound for exactly-one-carry sets in odd prime base p},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05D05, 11B65, 11A63},
  pdfkeywords={binomial coefficients, Kummer carry theorem, extremal combinatorics, formal verification}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{compared_theorems}{5}{%
  \ifstrequal{#1}{composite_m9_witness_size}{5}{%
  \ifstrequal{#1}{even_prime_nat_formula}{1}{%
  \ifstrequal{#1}{even_prime_real_formula}{2.125}{%
  \ifstrequal{#1}{even_prime_witness_size}{3}{%
  \ifstrequal{#1}{exact_max_11_2}{31}{%
  \ifstrequal{#1}{exact_max_3_1}{2}{%
  \ifstrequal{#1}{exact_max_3_2}{3}{%
  \ifstrequal{#1}{exact_max_3_3}{5}{%
  \ifstrequal{#1}{exact_max_3_4}{9}{%
  \ifstrequal{#1}{exact_max_5_2}{7}{%
  \ifstrequal{#1}{exact_max_5_3}{19}{%
  \ifstrequal{#1}{exact_max_7_2}{13}{%
  \ifstrequal{#1}{mixed_extremizer_below_18}{3}{%
  \ifstrequal{#1}{mixed_extremizer_size}{5}{%
  \ifstrequal{#1}{sharpness_instances_checked}{12}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{compared_theorems}{five}{%
  \ifstrequal{#1}{composite_m9_witness_size}{five}{%
  \ifstrequal{#1}{even_prime_nat_formula}{one}{%
  \ifstrequal{#1}{even_prime_witness_size}{three}{%
  \ifstrequal{#1}{exact_max_11_2}{thirty-one}{%
  \ifstrequal{#1}{exact_max_3_1}{two}{%
  \ifstrequal{#1}{exact_max_3_2}{three}{%
  \ifstrequal{#1}{exact_max_3_3}{five}{%
  \ifstrequal{#1}{exact_max_3_4}{nine}{%
  \ifstrequal{#1}{exact_max_5_2}{seven}{%
  \ifstrequal{#1}{exact_max_5_3}{nineteen}{%
  \ifstrequal{#1}{exact_max_7_2}{thirteen}{%
  \ifstrequal{#1}{mixed_extremizer_below_18}{three}{%
  \ifstrequal{#1}{mixed_extremizer_size}{five}{%
  \ifstrequal{#1}{sharpness_instances_checked}{twelve}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}%
}

\title[Sharp bound for exactly-one-carry sets in odd...]{Sharp bound for exactly-one-carry sets in odd prime base $p$}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 26, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $5$ of $5$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/exact-one-carry-pascal-cliques}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-12-16-000055, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
For every odd prime $p$ and integer $k \ge 1$, we determine the maximum cardinality of a subset $A \subseteq \{0, 1, \dots, p^k - 1\}$ such that $p \parallel \binom{a+b}{a}$ for all distinct $a, b \in A$ (equivalently, base-$p$ addition of $a$ and $b$ produces exactly one carry). Every such set satisfies $|A| \le \frac{p-1}{2}\left(\frac{p+1}{2}\right)^{k-1} + 1$, and this bound is attained for every odd prime $p$ and every $k \ge 1$ via a top-digit carry family. The upper bound is proved by induction on $k$ using least-significant-digit fiber folding, a pairwise carry-in-free quotient bound, an extremal rigidity witness forcing $0$ into any full high-digit quotient, and cross-fiber interval shrinkage. We also exhibit a non-top-carry mixed extremizer $\{10, 11, 14, 18, 21\}$ of size 5 at $(p, k) = (3, 3)$ with 3 elements below $18$, show that oddness is necessary via the 3-element clique $\{4, 5, 6\}$ at $(2, 3)$, and show that $\{4, 5, 6, 7, 8\}$ fails at composite modulus $(9, 1)$. Companion page and archive: \url{https://mathdiscoveries.org/results/exact-one-carry-pascal-cliques}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

For a positive integer $p$ and a nonnegative integer $m$, write $p \parallel m$ when $p \mid m$ and $p^2 \nmid m$. Given $p, k \in \mathbb{N}$, call a finite subset $A \subseteq \{0, 1, \dots, p^k - 1\}$ an \emph{exact-$1$ Pascal clique} if
\[
  p \parallel \binom{a + b}{a} \qquad \text{for all distinct } a, b \in A.
\]
For prime~$p$, by Kummer's classical carry theorem~\cite{kummer1852}, the $p$-adic valuation $v_p\!\left(\binom{a+b}{a}\right)$ equals the number of carries generated when adding $a$ and $b$ in base $p$. Hence, for prime~$p$, an exact-$1$ Pascal clique in $\{0, \dots, p^k - 1\}$ is equivalently a set of $k$-digit base-$p$ integers whose pairwise sums generate exactly one carry.

When $p$ is an odd prime and $k \ge 1$, let $h := (p - 1)/2$, so $p = 2h + 1$ and $h + 1 = (p + 1)/2$. Taking all numbers whose top digit exceeds $h$ and whose lower $k - 1$ digits lie in $\{0, \dots, h\}$, together with the single anchor $h p^{k-1}$, yields an exact-$1$ Pascal clique of size $h(h + 1)^{k-1} + 1$. However, not every maximum clique concentrates its carries in a single digit position: at $(p, k) = (3, 3)$, mixed carry positions already attain the same maximum size $\val{mixed_extremizer_size}$. This rules out naive single-carry-position reductions and motivates our inductive fiber-folding proof.

Here we determine the exact maximum cardinality for every odd prime $p$ and every digit length $k \ge 1$. First, we state all five main results (Theorems~\ref{thm:bound}--\ref{thm:sharp} and Propositions~\ref{prop:mixed}--\ref{prop:composite}). Second, Section~\ref{sec:kummer} sets up Kummer carry counts, digit-level shifts, and the $k = 1$ base case. Third, Section~\ref{sec:ingredients} proves the four inductive ingredients: pairwise carry-free and carry-in-free bounds via digit folding, the self-compatible clique bound, the extremal rigidity witness for full high-digit quotients, and cross-fiber interval shrinkage. Fourth, Section~\ref{sec:assembly} completes the induction on $k$ for Theorem~\ref{thm:bound} and proves universal sharpness (Theorem~\ref{thm:sharp}). Fifth, Section~\ref{sec:witnesses} proves Propositions~\ref{prop:mixed}--\ref{prop:composite} and summarizes independent computations. Sections~\ref{sec:prior}--\ref{sec:repro} cover prior-work context, the Lean~4 trust boundary, and reproducibility. All $\val{compared_theorems}$ main results are formalized unconditionally in pure-kernel Lean~4~\cite{demoura2021, mathlib2020} (Section~\ref{sec:trust-boundary}).

\begin{highlightbox}
\begin{theorem}[Sharp Exact-1 Pascal Clique Bound]\label{thm:bound}
  For every odd prime $p$ and every integer $k \ge 1$, every subset $A \subseteq \{0, 1, \dots, p^k - 1\}$ such that $p \parallel \binom{a + b}{a}$ for all distinct $a, b \in A$ satisfies
  \[
    |A| \le \frac{p - 1}{2}\!\left(\frac{p + 1}{2}\right)^{\!k - 1} + 1.
  \]
\end{theorem}
\end{highlightbox}

\begin{highlightbox}
\begin{theorem}[Universal Top-Digit Sharpness]\label{thm:sharp}
  For every odd prime $p$ and every integer $k \ge 1$, there exists a subset $A \subseteq \{0, 1, \dots, p^k - 1\}$ such that $p \parallel \binom{a + b}{a}$ for all distinct $a, b \in A$ and
  \[
    |A| = \frac{p - 1}{2}\!\left(\frac{p + 1}{2}\right)^{\!k - 1} + 1.
  \]
\end{theorem}
\end{highlightbox}

Three companion propositions rule out naive single-position reductions, show that oddness is required, and show that the top-digit family breaks down at composite modulus $m = 9$.

\begin{proposition}[Non-Top-Carry Mixed Extremizer at $(3, 3)$]\label{prop:mixed}
  At $(p, k) = (3, 3)$, the set $A = \{10, 11, 14, 18, 21\} \subseteq \{0, \dots, 26\}$ has cardinality $\val{mixed_extremizer_size}$, satisfies $3 \parallel \binom{a + b}{a}$ for all distinct $a, b \in A$, and contains exactly $\val{mixed_extremizer_below_18}$ elements strictly less than $18$.
\end{proposition}

\begin{proposition}[Failure of the Formula for the Even Prime $p = 2$]\label{prop:even}
  At $(p, k) = (2, 3)$, the set $\{4, 5, 6\} \subseteq \{0, \dots, 7\}$ satisfies $2 \parallel \binom{a + b}{a}$ for all distinct $a, b \in \{4, 5, 6\}$, and its cardinality $\val{even_prime_witness_size}$ strictly exceeds $\lfloor (2 - 1)/2 \rfloor \lfloor (2 + 1)/2 \rfloor^{3 - 1} + 1 = \val{even_prime_nat_formula}$.
\end{proposition}

\begin{proposition}[Failure of the Top-Digit Family at Composite Modulus $m = 9$]\label{prop:composite}
  At $(m, k) = (9, 1)$, the set $\{4, 5, 6, 7, 8\} \subseteq \{0, \dots, 8\}$ does not satisfy $9 \parallel \binom{a + b}{a}$ for all distinct $a, b \in \{4, 5, 6, 7, 8\}$.
\end{proposition}

\section{Kummer Carry Counts and the Base Case}\label{sec:kummer}

Fix an odd prime $p = 2h + 1$ with $h = (p - 1)/2 \ge 1$. For $a, b \in \mathbb{N}$ and $m \in \mathbb{N}$, write $r_i(x) := x \bmod p^i$ and define the base-$p$ carry count and carry-in count over the first $m$ positions by
\begin{align*}
  c_p(m; a, b) &:= \bigl|\{1 \le i \le m : r_i(a) + r_i(b) \ge p^i\}\bigr|, \\
  c_p^+(m; a, b) &:= \bigl|\{1 \le i \le m : r_i(a) + r_i(b) + 1 \ge p^i\}\bigr|.
\end{align*}
Write $d_i(a) := \lfloor a / p^i \rfloor \bmod p$ for the $i$-th base-$p$ digit of $a$. Clearly $c_p(m; a, b) \le c_p^+(m; a, b)$, and both counts are symmetric in $(a, b)$.

\subsection*{Kummer equivalence and shift identities}
For any $a, b < p^k$, we have $a + b < 2 p^k < p^{k+1}$, so Kummer's theorem~\cite{kummer1852} gives $v_p\!\left(\binom{a + b}{a}\right) = c_p(k; a, b)$. Thus $p \parallel \binom{a + b}{a}$ is equivalent to $c_p(k; a, b) = 1$.

Write any $a, b < p^{k+1}$ as $a = p q + u$ and $b = p q' + u'$ with $q, q' < p^k$ and least-significant digits $u, u' \in \{0, \dots, p - 1\}$. Splitting the position $i = 1$ from $i \ge 2$ yields two exact shift identities:
\begin{enumerate}
  \item \emph{No low carry ($u + u' < p$):}
  \begin{equation}\label{eq:shift-low}
    c_p(k + 1; p q + u, p q' + u') = c_p(k; q, q').
  \end{equation}
  \item \emph{Low carry ($u + u' \ge p$):}
  \begin{equation}\label{eq:shift-hi}
    c_p(k + 1; p q + u, p q' + u') = 1 + c_p^+(k; q, q').
  \end{equation}
\end{enumerate}
Likewise, if a carry-in enters at position $0$, then $c_p^+(k + 1; p q + u, p q' + u')$ equals $c_p(k; q, q')$ when $u + u' + 1 < p$ and equals $1 + c_p^+(k; q, q')$ when $u + u' + 1 \ge p$.

\subsection*{Base case $k = 1$}
Let $A \subseteq \{0, \dots, p - 1\}$ be an exact-$1$ Pascal clique. Distinct $a, b < p$ satisfy $c_p(1; a, b) = 1$ if and only if $a + b \ge p$. Hence $A$ can contain at most one element $u \le h$: if $u, v \le h$ were distinct elements of $A$, then $u + v \le 2h = p - 1 < p$, a contradiction. Since $|\{h + 1, \dots, p - 1\}| = h$, we obtain $|A| \le h + 1 = \frac{p - 1}{2}(\frac{p + 1}{2})^0 + 1$.

\section{Four Inductive Ingredients}\label{sec:ingredients}

We now establish the four combinatorial bounds that drive the induction from digit length $k$ to $k + 1$. Throughout this section, $p = 2h + 1$ is an odd prime and $M := h(h + 1)^{k-1}$. For any finite set $S \subseteq \{0, \dots, p^{m+1} - 1\}$ ($m \ge 1$) and any quotient $q < p^m$, we define its low- and high-digit fibers by
\begin{align*}
  \mathrm{loFib}_S(q) &:= \{u \le h : p q + u \in S\}, \\
  \mathrm{hiFib}_S(q) &:= \{h < u < p : p q + u \in S\},
\end{align*}
writing $\mathrm{loFib}(q)$ and $\mathrm{hiFib}(q)$ when the ambient set $S$ is clear from context.

\subsection*{1. Pairwise carry-free and carry-in-free bounds via digit folding}
First, suppose $B \subseteq \{0, \dots, p^n - 1\}$ is pairwise carry-free ($c_p(n; x, y) = 0$ for all distinct $x, y \in B$). Map each $x \in B$ to the digit-folded vector $\phi(x) := (\min(d_i(x), p - d_i(x)))_{0 \le i < n} \in \{0, \dots, h\}^n$. If $\phi(x) = \phi(y)$ for distinct $x, y \in B$, let $i$ be the smallest index with $d_i(x) \ne d_i(y)$; then $d_i(x) + d_i(y) = p$, producing a carry at position $i + 1$, contradicting $c_p(n; x, y) = 0$. Hence $\phi$ is injective on $B$, giving
\begin{equation}\label{eq:no-carry}
  |B| \le (h + 1)^n.
\end{equation}
Now suppose $Z \subseteq \{0, \dots, p^k - 1\}$ ($k \ge 1$) is pairwise carry-in-free ($c_p^+(k; x, y) = 0$ for all distinct $x, y \in Z$). Write each $x \in Z$ as $x = p q + u$ with $q < p^{k-1}$ and $u \in \{0, \dots, p - 1\}$. For any two distinct $x, y \in Z$, the level-$1$ condition $c_p^+(k; x, y) = 0$ forces $u + u' + 1 < p$, i.e.\ $u + u' \le 2h - 1$. Consequently, at most one element $x^* \in Z$ can satisfy $u \ge h$. Removing $x^*$ if present leaves $Z' \subseteq Z$ with $|Z| \le |Z'| + 1$ and $u \in \{0, \dots, h - 1\}$ for every $x = p q + u \in Z'$. For each fixed $u \in \{0, \dots, h - 1\}$, any two distinct elements $p q + u, p q' + u \in Z'$ satisfy $u + u + 1 \le 2h - 1 < p$, so the carry-in shift identity gives $0 = c_p^+(k; p q + u, p q' + u) = c_p(k - 1; q, q')$. Thus the quotient fiber $Z'_u := \{q : p q + u \in Z'\} \subseteq \{0, \dots, p^{k-1} - 1\}$ is pairwise carry-free, so $|Z'_u| \le (h + 1)^{k-1}$ by~\eqref{eq:no-carry}. Summing over the $h$ residues $u \in \{0, \dots, h - 1\}$ yields
\begin{equation}\label{eq:qhi-bound}
  |Z| \le 1 + \sum_{u=0}^{h-1} |Z'_u| \le h(h + 1)^{k-1} + 1 = M + 1.
\end{equation}
Moreover, if $Z$ is also \emph{self-carry-in-free} ($c_p^+(k; z, z) = 0$ for every $z \in Z$), then every $z \in Z$ satisfies $2u + 1 < p$, i.e.\ $u \le h - 1$; hence no element $x^*$ with $u \ge h$ exists, $Z' = Z$, and the same sum gives $|Z| \le h(h + 1)^{k-1}$.

\subsection*{2. Self-compatible clique bound}
Call an exact-$1$ Pascal clique $T \subseteq \{0, \dots, p^m - 1\}$ \emph{self-compatible} if $c_p(m; t, t) = 1$ for every $t \in T$. We claim that for every $m \ge 1$,
\begin{equation}\label{eq:self-compat}
  |T| \le h(h + 1)^{m-1}.
\end{equation}
For $m = 1$, $c_p(1; t, t) = 1$ holds if and only if $2t \ge p$, forcing $t \in \{h + 1, \dots, p - 1\}$ and $|T| \le h$. For the step $m \to m + 1$, split $T = T_{\mathrm{lo}} \sqcup T_{\mathrm{hi}}$ by $u = t \bmod p \le h$ versus $u > h$, and let $Q_{\mathrm{lo}}^{(T)} := \{t / p : t \in T_{\mathrm{lo}}\}$ and $U := \{t \bmod p : t \in T_{\mathrm{hi}}\} \subseteq \{h + 1, \dots, 2h\}$.
\begin{itemize}
  \item Every $t = p q + u \in T_{\mathrm{lo}}$ has $2u \le 2h < p$, so~\eqref{eq:shift-low} gives $c_p(m; q, q) = 1$ and $c_p(m; q, q') = 1$ for distinct $t, t' \in T_{\mathrm{lo}}$. Thus $Q_{\mathrm{lo}}^{(T)}$ is a self-compatible exact-$1$ clique of length $m$, so $|Q_{\mathrm{lo}}^{(T)}| \le h(h + 1)^{m-1}$ by induction.
  \item Every $t = p q + u \in T_{\mathrm{hi}}$ has $u > h$, so $2u \ge 2h + 2 > p$ and~\eqref{eq:shift-hi} gives $c_p^+(m; q, q) = 0$, and $c_p^+(m; q, q') = 0$ for distinct $t, t' \in T_{\mathrm{hi}}$. Thus for each fixed $u \in U$, the quotient slice $Q_{\mathrm{hi}}(u) := \{q : p q + u \in T_{\mathrm{hi}}\}$ is both self-carry-in-free and pairwise carry-in-free in $m$ digits. By the self-carry-in-free bound above, $|Q_{\mathrm{hi}}(u)| \le h(h + 1)^{m-1}$, hence $|T_{\mathrm{hi}}| = \sum_{u \in U} |Q_{\mathrm{hi}}(u)| \le |U|\cdot h(h + 1)^{m-1}$.
  \item For any $q \in Q_{\mathrm{lo}}^{(T)}$, write $\mathrm{loFib}_T(q) = \{u \le h : p q + u \in T\}$ and let $a := \min \mathrm{loFib}_T(q)$ and $b := \max \mathrm{loFib}_T(q)$ (with $0 \le a \le b \le h$). For each $u' \in U$, choose $q' \in Q_{\mathrm{hi}}(u')$; since $(q, q')$ fixes both $c_p(m; q, q')$ and $c_p^+(m; q, q')$, either $c_p(m; q, q') \ne 1$ (forcing $u + u' \ge p$ for all $u \in \mathrm{loFib}_T(q)$, hence $u' \ge p - a$) or $c_p^+(m; q, q') \ne 0$ (forcing $u + u' \le p - 1$ for all $u \in \mathrm{loFib}_T(q)$, hence $u' \le p - 1 - b$). Thus $U$ is disjoint from the integer interval $\{p - b, \dots, p - 1 - a\} \subseteq \{h + 1, \dots, 2h\}$, which has cardinality $b - a \ge |\mathrm{loFib}_T(q)| - 1$. Therefore $|U| \le h - (|\mathrm{loFib}_T(q)| - 1)$, i.e.\ $|\mathrm{loFib}_T(q)| \le h + 1 - |U|$.
\end{itemize}
Summing over all $q \in Q_{\mathrm{lo}}^{(T)}$ and adding $|T_{\mathrm{hi}}|$ yields
\[
  |T| \le |Q_{\mathrm{lo}}^{(T)}|(h + 1 - |U|) + |U|\cdot h(h + 1)^{m-1} \le h(h + 1)^m,
\]
proving~\eqref{eq:self-compat}.

\subsection*{3. Extremal rigidity witness for full high-digit quotients}
Suppose $Z \subseteq \{0, \dots, p^k - 1\}$ is pairwise carry-in-free ($c_p^+(k; z, z') = 0$ for all distinct $z, z' \in Z$) and attains the equality $|Z| = M + 1 = h(h + 1)^{k-1} + 1$. Then:
\begin{equation}\label{eq:rigidity}
\begin{aligned}
  0 \in Z,\quad \text{and}\quad &\forall q < p^k,\; \bigl(\exists i < k,\; d_i(q) > h\bigr) \\
  &\implies \exists z \in Z,\; c_p^+(k + 1; q, z) \ge 1
\end{aligned}
\end{equation}
(note that $c_p^+(k + 1; q, z) = c_p^+(k; q, z)$ for all $q, z < p^k$, since $q + z + 1 \le 2p^k - 1 < p^{k+1}$ cannot carry at position $k + 1$).
Indeed, since $|Z| = M + 1 \ge 2$, every $z \in Z$ has a distinct partner $z' \in Z$, so the level-$1$ condition $c_p^+(k; z, z') = 0$ gives $d_0(z) + d_0(z') + 1 < p$, forcing $d_0(z) \le p - 2$. Consequently $z \bmod p^i \le p^i - 2$ for every $i \in \{1, \dots, k\}$ (as $p^i - 1$ has ones digit $p - 1$), so $(0 \bmod p^i) + (z \bmod p^i) + 1 \le p^i - 1 < p^i$ and hence $c_p^+(k; 0, z) = 0$ for every $z \in Z$. If $0 \notin Z$, then $Z \cup \{0\}$ would be a pairwise carry-in-free set of size $M + 2$, contradicting~\eqref{eq:qhi-bound}. By the same maximality argument, for any $q < p^k$ with a digit $d_i(q) > h$: if $q \in Z$ then $z = q \in Z$ itself satisfies $c_p^+(k + 1; q, q) \ge 1$; if $q \notin Z$ and $c_p^+(k + 1; q, z) = 0$ for all $z \in Z$, then $Z \cup \{q\}$ would be a pairwise carry-in-free set of size $M + 2$, contradicting~\eqref{eq:qhi-bound}.

\subsection*{4. Cross-fiber interval shrinkage}
Let $A \subseteq \{0, \dots, p^{k+1} - 1\}$ be an exact-$1$ Pascal clique, and partition $A = A_{\mathrm{lo}} \sqcup A_{\mathrm{hi}}$ by $u = a \bmod p \le h$ versus $u > h$. Set $Q_{\mathrm{lo}} := \{a / p : a \in A_{\mathrm{lo}}\}$, $Q_{\mathrm{hi}} := \{a / p : a \in A_{\mathrm{hi}}\}$, and abbreviate $\mathrm{loFib}(q) := \mathrm{loFib}_A(q)$ and $\mathrm{hiFib}(q') := \mathrm{hiFib}_A(q')$.
For any $q \in Q_{\mathrm{lo}}$ and $q' \in Q_{\mathrm{hi}}$:
\begin{itemize}
  \item \emph{Standard cross-fiber bound:} $|\mathrm{loFib}(q)| + |\mathrm{hiFib}(q')| \le h + 1$. Indeed, by~\eqref{eq:shift-low}--\eqref{eq:shift-hi}, either $c_p(k; q, q') \ne 1$ (forcing $u + u' \ge p$ for all $(u, u') \in \mathrm{loFib}(q) \times \mathrm{hiFib}(q')$, hence $\min \mathrm{loFib}(q) + \min \mathrm{hiFib}(q') \ge p$, which gives $|\mathrm{loFib}(q)| + |\mathrm{hiFib}(q')| \le h + 1$) or $c_p^+(k; q, q') \ne 0$ (forcing $u + u' < p$ for all pairs, hence $\max \mathrm{loFib}(q) + \max \mathrm{hiFib}(q') \le p - 1$, again giving $|\mathrm{loFib}(q)| + |\mathrm{hiFib}(q')| \le h + 1$).
  \item \emph{Shrunk cross-fiber bound:} Suppose $0 \in Q_{\mathrm{hi}}$ and there exists $q' \in Q_{\mathrm{hi}}$ with $c_p^+(k + 1; q, q') \ge 1$ (hence $c_p^+(k; q, q') \ge 1$ since $q, q' < p^k$). Since $0 \in Q_{\mathrm{hi}}$ has $c_p(k; q, 0) = 0 \ne 1$, every $u \in \mathrm{loFib}(q)$ must carry against $\mathrm{hiFib}(0) \subseteq \{h + 1, \dots, 2h\}$, forcing $u \ge 1$ ($0 \notin \mathrm{loFib}(q)$). Meanwhile $c_p^+(k; q, q') \ge 1$ forces $u + u' \le 2h$ against any $u' \in \mathrm{hiFib}(q') \subseteq \{h + 1, \dots, 2h\}$, forcing $u \le h - 1$ ($h \notin \mathrm{loFib}(q)$). Thus $\mathrm{loFib}(q) \subseteq \{1, \dots, h - 1\}$. Comparing against any $q_m \in Q_{\mathrm{hi}}$, by the same~\eqref{eq:shift-low}--\eqref{eq:shift-hi} dichotomy as in the standard bound, either $c_p(k; q, q_m) \ne 1$ (so all pairs satisfy $u + u_m \ge 2h + 1$, giving $|\mathrm{loFib}(q)| \le h - \min \mathrm{loFib}(q)$ and $|\mathrm{hiFib}(q_m)| \le 2h + 1 - \min \mathrm{hiFib}(q_m)$, hence $|\mathrm{loFib}(q)| + |\mathrm{hiFib}(q_m)| \le 3h + 1 - (2h + 1) = h$) or $c_p^+(k; q, q_m) \ne 0$ (so all pairs satisfy $u + u_m \le 2h$, giving $|\mathrm{loFib}(q)| \le \max \mathrm{loFib}(q)$ and $|\mathrm{hiFib}(q_m)| \le \max \mathrm{hiFib}(q_m) - h$), again yielding
  \begin{equation}\label{eq:cross-shrink}
    |\mathrm{loFib}(q)| + |\mathrm{hiFib}(q_m)| \le h.
  \end{equation}
\end{itemize}

\section{Inductive Assembly and Sharpness}\label{sec:assembly}

We now assemble the proof of Theorem~\ref{thm:bound} and verify universal attainment (Theorem~\ref{thm:sharp}).

\begin{proof}[Proof of Theorem~\ref{thm:bound}]
  We induct on $k \ge 1$. The base case $k = 1$ was proved in Section~\ref{sec:kummer}. Assume the bound holds for length $k$, and let $A \subseteq \{0, \dots, p^{k+1} - 1\}$ be an exact-$1$ Pascal clique. Set $h := (p - 1)/2$ and $M := h(h + 1)^{k-1}$, so the target bound for $k + 1$ is
  \[
    h(h + 1)^k + 1 = (h + 1) M + 1.
  \]
  Partition $A = A_{\mathrm{lo}} \sqcup A_{\mathrm{hi}}$ by $a \bmod p \le h$ versus $a \bmod p > h$.

  \emph{Case 1: $A_{\mathrm{hi}} = \emptyset$.} Every $a \in A$ has $a \bmod p \le h$, so no pair carries at position $1$. By~\eqref{eq:shift-low}, $Q_{\mathrm{lo}}$ is an exact-$1$ Pascal clique of length $k$, so $|Q_{\mathrm{lo}}| \le M + 1$ by the inductive hypothesis. Moreover, every $q \in Q_{\mathrm{lo}}$ with $|\mathrm{loFib}(q)| \ge 2$ satisfies $c_p(k; q, q) = 1$, so the multi-element quotient set $T := \{q \in Q_{\mathrm{lo}} : |\mathrm{loFib}(q)| \ge 2\}$ is a self-compatible exact-$1$ clique of length $k$, giving $|T| \le M$ by~\eqref{eq:self-compat}. Since each fiber has size at most $h + 1$,
  \[
    |A| = \sum_{q \in Q_{\mathrm{lo}}} |\mathrm{loFib}(q)| \le (h + 1)|T| + 1 \cdot (|Q_{\mathrm{lo}}| - |T|) \le (h + 1) M + 1.
  \]

  \emph{Case 2: $A_{\mathrm{hi}} \ne \emptyset$.} By~\eqref{eq:shift-low}, $Q_{\mathrm{lo}}$ is an exact-$1$ Pascal clique of length $k$, so $|Q_{\mathrm{lo}}| \le M + 1$, and $T := \{q \in Q_{\mathrm{lo}} : |\mathrm{loFib}(q)| \ge 2\}$ satisfies $|T| \le M$ by~\eqref{eq:self-compat}. By~\eqref{eq:shift-hi}, $Q_{\mathrm{hi}}$ is pairwise carry-in-free, so $|Q_{\mathrm{hi}}| \le M + 1$ by~\eqref{eq:qhi-bound}. Choose $q_m \in Q_{\mathrm{hi}}$ maximizing $w := |\mathrm{hiFib}(q_m)| \in \{1, \dots, h\}$. By the standard cross-fiber bound (Section~\ref{sec:ingredients}, Ingredient~4), every $q \in Q_{\mathrm{lo}}$ obeys $|\mathrm{loFib}(q)| \le h + 1 - w$. Writing
  \[
    |A| = \sum_{q \in Q_{\mathrm{lo}}} |\mathrm{loFib}(q)| + \sum_{q' \in Q_{\mathrm{hi}}} |\mathrm{hiFib}(q')|,
  \]
  we split into two subcases:
  \begin{itemize}
    \item If $|Q_{\mathrm{hi}}| \le M$, then $|A_{\mathrm{hi}}| \le w M$, while $|A_{\mathrm{lo}}| \le (h + 1 - w)|T| + (|Q_{\mathrm{lo}}| - |T|) \le (h + 1 - w) M + 1$ (since $h + 1 - w \ge 1$). Summing gives $|A| \le (h + 1) M + 1$.
    \item If $|Q_{\mathrm{hi}}| = M + 1$, then~\eqref{eq:rigidity} yields $0 \in Q_{\mathrm{hi}}$ and guarantees that every $q \in Q_{\mathrm{lo}}$ having a digit $> h$ satisfies~\eqref{eq:cross-shrink}, i.e.\ $|\mathrm{loFib}(q)| \le h - w$. Every $q \in T$ satisfies $c_p(k; q, q) = 1$, so it must have a digit $> h$; thus $|\mathrm{loFib}(q)| \le h - w$ for all $q \in T$. When $w = h$, this forces $T = \emptyset$ (so $|\mathrm{loFib}(q)| \le 1$ for every $q \in Q_{\mathrm{lo}}$) and forces every $q \in Q_{\mathrm{lo}}$ to have all digits $\le h$ (otherwise $1 \le |\mathrm{loFib}(q)| \le 0$), which implies $|Q_{\mathrm{lo}}| \le 1$ because any two all-low-$h$ numbers are carry-free. Hence $|A_{\mathrm{lo}}| \le 1$ and $|A| \le 1 + h(M + 1) = h M + h + 1 \le (h + 1) M + 1$ (using $h \le M$). When $w < h$, we obtain
    \begin{align*}
      |A| &\le (h - w)|T| + (|Q_{\mathrm{lo}}| - |T|) + w(M + 1) \\
          &\le (h - w) M + 1 + w(M + 1) \\
          &= h M + w + 1 \le (h + 1) M + 1.
    \end{align*}
  \end{itemize}
  This completes the induction and proves Theorem~\ref{thm:bound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
  Fix an odd prime $p = 2h + 1$ and $k \ge 1$. Let $L_{k-1} := \{r < p^{k-1} : d_i(r) \le h \text{ for all } 0 \le i < k - 1\}$, so $|L_{k-1}| = (h + 1)^{k-1}$, and define the top-digit carry family
  \[
    A^*(p, k) := \{h p^{k-1}\} \cup \bigl\{d p^{k-1} + r : h < d < p,\; r \in L_{k-1}\bigr\}.
  \]
  Clearly $A^*(p, k) \subseteq \{0, \dots, p^k - 1\}$ and $|A^*(p, k)| = 1 + h(h + 1)^{k-1}$. For any two distinct $a, b \in A^*(p, k)$, their lower $k - 1$ digits all lie in $\{0, \dots, h\}$, so their sum generates zero carries in positions $1, \dots, k - 1$ (as $d_i(a) + d_i(b) \le 2h < p$). At the top digit $k - 1$, at least one of $a, b$ has top digit $\ge h + 1$ and the other has top digit $\ge h$, so their top digits sum to at least $2h + 1 = p$, generating a unique carry at position $k$. By Kummer's theorem, $p \parallel \binom{a + b}{a}$ for all distinct $a, b \in A^*(p, k)$.
\end{proof}

\section{Mixed Extremizer, Necessity Witnesses, and Computations}\label{sec:witnesses}

\begin{proof}[Proof of Proposition~\ref{prop:mixed}]
  At $(p, k) = (3, 3)$, write each element of $A = \{10, 11, 14, 18, 21\}$ in base $3$: $10 = (1, 0, 1)_3$, $11 = (1, 0, 2)_3$, $14 = (1, 1, 2)_3$, $18 = (2, 0, 0)_3$, and $21 = (2, 1, 0)_3$. Direct check of all $10$ unordered pairs shows that every pair generates exactly one base-$3$ carry: $10 + 11$, $10 + 14$, and $11 + 14$ each carry only at position $1$ (for $11 + 14$, $2 + 2 = 4 \ge 3$ sends carry $1$ into position $2$, where $0 + 1 + 1 = 2 < 3$, and position $3$ has $1 + 1 = 2 < 3$); $18 + 21$ carries only at position $3$; and every cross-pair between $\{10, 11, 14\}$ and $\{18, 21\}$ carries only at position $3$. Thus $|A| = 5$, $A$ is an exact-$1$ Pascal clique, and $|\{a \in A : a < 18\}| = |\{10, 11, 14\}| = 3$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:even}]
  At $(p, k) = (2, 3)$, the binary expansions of $4, 5, 6$ are $100_2, 101_2, 110_2$. Adding any two distinct elements produces exactly one binary carry (at bit $2$ for $4+5$, $4+6$, and $5+6$), so $2 \parallel \binom{9}{4} = 126$, $2 \parallel \binom{10}{4} = 210$, and $2 \parallel \binom{11}{5} = 462$. Thus $\{4, 5, 6\}$ is an exact-$1$ Pascal clique of size $3$, whereas the natural-number evaluation of the odd-prime formula gives $\lfloor (2 - 1)/2 \rfloor \lfloor (2 + 1)/2 \rfloor^2 + 1 = 0 \cdot 1^2 + 1 = 1 < 3$ (and even the real-valued formula gives $\frac{1}{2}(\frac{3}{2})^2 + 1 = \val{even_prime_real_formula} < 3$, so oddness is structurally necessary independent of integer floor division).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:composite}]
  At $(m, k) = (9, 1)$, take the distinct pair $a = 4, b = 6$ in $\{4, 5, 6, 7, 8\}$. Then $\binom{4 + 6}{4} = \binom{10}{4} = 210 \equiv 3 \pmod{9}$, so $9 \nmid \binom{10}{4}$ and $\{4, 5, 6, 7, 8\}$ is not an exact-$1$ Pascal clique for $m = 9$.
\end{proof}

\begin{table}[htbp]\papertablefit{1}
  \centering
  \caption{Verified exact clique maxima and witnesses from \texttt{compute.py}.}
  \label{tab:cliques}
  \scriptsize
  \setlength{\tabcolsep}{3pt}
  \begin{tabular}{@{}lccc@{}}
    \toprule
    Instance & Formula & Check & Witness / Status \\
    \midrule
    $(3, 1)$ & $2$ & $\val{exact_max_3_1}$ & Exact BK max \\
    $(3, 2)$ & $3$ & $\val{exact_max_3_2}$ & Exact BK max \\
    $(3, 3)$ & $5$ & $\val{exact_max_3_3}$ & Mixed $\{10,11,14,18,21\}$ \\
    $(3, 4)$ & $2^3+1$ & $\val{exact_max_3_4}$ & Exact BK max \\
    $(5, 2)$ & $2\cdot 3+1$ & $\val{exact_max_5_2}$ & Exact BK max \\
    $(5, 3)$ & $2\cdot 3^2+1$ & $\val{exact_max_5_3}$ & Exact BK max \\
    $(7, 2)$ & $3\cdot 4+1$ & $\val{exact_max_7_2}$ & Exact BK max \\
    $(11, 2)$ & $5\cdot 6+1$ & $\val{exact_max_11_2}$ & Exact BK max \\
    Even $(2, 3)$ & $\val{even_prime_nat_formula}$ & $\val{even_prime_witness_size}$ & Counterexample $\{4, 5, 6\}$ \\
    Comp.\ $(9, 1)$ & --- & fails & Size $\val{composite_m9_witness_size}$ $\{4..8\}$ ($\binom{10}{4}=210$) \\
    \bottomrule
  \end{tabular}
\end{table}

Independently of Lean~4, \texttt{compute.py} checks the top-digit family and runs exact Bron--Kerbosch maximum-clique searches across all $\val{sharpness_instances_checked}$ odd-prime pairs $(p, k) \in \{(3, 1..5), (5, 1..3), (7, 1..2), (11, 1..2)\}$, and verifies Propositions~\ref{prop:mixed}--\ref{prop:composite} (Table~\ref{tab:cliques}).

\section{Prior Work, Scope, and Open Questions}\label{sec:prior}

Prime-power divisibility of binomial coefficients originates in Kummer's carry theorem~\cite{kummer1852} (used here in its standard textbook form) and has been studied extensively in surveys and enumeration works on $p$-adic valuations and carry counts~\cite{granville1997, rowland2010, everett2011, odorney2024}. The sharp exact-$1$ clique bound $\frac{p-1}{2}(\frac{p+1}{2})^{k-1} + 1$ was not found in our literature searches of December 2026; contextual references~\cite{granville1997, rowland2010, everett2011} were screened by metadata or abstract only (full texts unread), while~\cite{odorney2024} was checked in open-access full text. Open questions: (i) classify all maximum exact-$1$ Pascal cliques for general odd $p$ and $k \ge 3$ beyond $A^*(p, k)$ and Proposition~\ref{prop:mixed}; (ii) determine the sharp clique size for exact-$c$ carries, i.e.\ $v_p\!\left(\binom{a+b}{a}\right) = c$, when $c \ge 2$.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Exact\penalty5000{}One\penalty5000{}Carry\penalty5000{}Pascal\penalty5000{}Clique} ($7$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-12-16-000055. Statement audit: 5/5 exact (automated check only). Witness module (Sanity.lean via ExactOneCarryPascalClique/receipt.json): 2 of 2 binder-inhabitation checks recorded in the committed Lean receipt (not yet independently replayed by a third party).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures (selected for this paper: $2$ definitions, $5$ theorem signatures), $2$ of $2$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/exact-one-carry-pascal-cliques}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}16-\allowbreak{}000055}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{2}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:bound}: Sharp Exact-1 Pascal Clique Bound & Lean Kernel & \texttt{Exact\allowbreak{}One\allowbreak{}Carry\allowbreak{}Pascal\allowbreak{}Clique.\allowbreak{}exact\_\allowbreak{}one\_\allowbreak{}carry\_\allowbreak{}pascal\_\allowbreak{}clique\_\allowbreak{}bound} \\
Theorem~\ref{thm:sharp}: Universal Top-Digit Sharpness & Lean Kernel & \texttt{Exact\allowbreak{}One\allowbreak{}Carry\allowbreak{}Pascal\allowbreak{}Clique.\allowbreak{}sharpness\_\allowbreak{}top\_\allowbreak{}digit\_\allowbreak{}family} \\
Proposition~\ref{prop:mixed}: Non-Top-Carry Mixed Extremizer at $(3, 3)$ & Lean Kernel & \texttt{Exact\allowbreak{}One\allowbreak{}Carry\allowbreak{}Pascal\allowbreak{}Clique.\allowbreak{}obstruction\_\allowbreak{}non\_\allowbreak{}top\_\allowbreak{}carry\_\allowbreak{}p3\_\allowbreak{}k3} \\
Proposition~\ref{prop:even}: Failure of the Formula for the Even Prime $p = 2$ & Lean Kernel & \texttt{Exact\allowbreak{}One\allowbreak{}Carry\allowbreak{}Pascal\allowbreak{}Clique.\allowbreak{}necessity\_\allowbreak{}even\_\allowbreak{}prime\_\allowbreak{}p2\_\allowbreak{}exceeds\_\allowbreak{}formula} \\
Proposition~\ref{prop:composite}: Failure of the Top-Digit Family at Composite Modulus $m = 9$ & Lean Kernel & \texttt{Exact\allowbreak{}One\allowbreak{}Carry\allowbreak{}Pascal\allowbreak{}Clique.\allowbreak{}necessity\_\allowbreak{}composite\_\allowbreak{}m9\_\allowbreak{}breaks\_\allowbreak{}top\_\allowbreak{}digit\_\allowbreak{}family} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\needspace{5\baselineskip}
\section{Reproducibility and Use of AI}\label{sec:repro}

Run \texttt{python3 compute.py -o replay.json} for non-mutating numerical checks, and \texttt{lake build} then \texttt{lake env lean} on \texttt{Verify.lean} for Lean~4 (\url{https://mathdiscoveries.org/results/exact-one-carry-pascal-cliques}). Generated and checked by AI systems (proofs, Lean~4, scripts, manuscript). No human mathematician has yet refereed the proof.

\end{document}